\documentclass[12pt,final]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[scale=0.75]{geometry}
\usepackage[colorlinks,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{thm}{Theorem}[section]
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\theoremstyle{definition}
\newtheorem{conjecture}{Conjecture}

\theoremstyle{remark}
\newtheorem{example}[thm]{Example}
\numberwithin{equation}{section}

\newcommand{\M}{\overline M}
\newcommand{\QQ}{\mathbb Q}
\DeclareMathOperator{\att}{att}
\DeclareMathOperator{\Pic}{Pic}
\newcommand{\cut}{\partial}
\hypersetup{pdftitle={The symmetric F-conjecture through 74 markings},
  pdfauthor={Maksym Fedorchuk}}

\title[The symmetric F-conjecture through 74 markings]
  {The symmetric F-conjecture through 74 markings}
\author{Maksym Fedorchuk}
\date{December 3, 2026}

\begin{document}
\begin{abstract}
We prove that every $S_n$-invariant F-nef divisor on $\M_{0,n}$ is
stratally effective boundary, and hence nef, for all $n\leq 74$.
By the Bridge Theorem of Gibney, Keel, and Morrison, this establishes the
F-conjecture for $\M_g$ for all $2\leq g\leq 74$ in characteristic different from $2$.
Using the ascent of effectivity lemma of Fedorchuk and Mellit, the problem
reduces to attaching maps indexed by strict partitions of length at least $9$.
For each of the $17{,}022$ such partitions with $n\leq 74$, we produce explicit
edge weights on the complete graph whose cut inequalities are certified as
non-negative rational combinations of the ambient F-inequalities.
We also construct a single uniform certificate covering every $9$-part
partition of the form $(d,2d,3d,4d,5d,w,x,y,z)$ with no upper bound on the
number of markings.
\end{abstract}
\maketitle

\section{Introduction}

An \emph{F-curve} on the Deligne--Mumford moduli space $\M_{g,n}$ is a
one-dimensional boundary stratum, and a divisor is called \emph{F-nef} if it
intersects every F-curve non-negatively. The F-conjecture predicts that a
divisor on $\M_{g,n}$ is nef if and only if it is F-nef~\cite[Conjecture~(0.2)]{GKM}.
Its symmetric genus-zero form is the following statement.

\begin{conjecture}[Symmetric F-conjecture]
An $S_n$-invariant divisor on $\M_{0,n}$ is nef if and only if it is F-nef.
\end{conjecture}

By the Bridge Theorem of Gibney, Keel, and Morrison~\cite[Theorem~(0.3)]{GKM},
the symmetric F-conjecture for $\M_{0,g}$ implies the F-conjecture for $\M_g$
in any characteristic other than $2$; moreover, Fedorchuk and
Mellit~\cite[Theorem~1.1 and Corollary~1.2]{FM} recently showed that the
symmetric F-conjecture for all $n$ is in fact equivalent to the full
F-conjecture for all $\M_{g,n}$ (away from characteristic~$2$).

A natural strategy in genus zero is to ask whether every F-nef divisor is
$\QQ$-linearly equivalent to an effective combination of boundary divisors
(the \emph{Strong F-conjecture}~\cite[Question~0.13]{GKM}), since a standard
restriction-to-the-boundary argument~\cite[Effective Dichotomy]{Mor}
shows that stratal boundary effectivity implies nefness. While the Strong
F-conjecture holds for $n\leq 6$~\cite{FG}, $n=7$~\cite{Lar}, and
$n=8$~\cite[Theorem~1.3]{FM}, Pixton~\cite{Pix} found counterexamples for all
$n\geq 12$, and by~\cite[Remark~4.5]{FM} even $S_n$-invariant F-nef divisors
fail to be stratally effective boundary for sufficiently large $n$ (disproving
\cite[Conjecture~4.4]{MS}). Nevertheless, in small and moderate ranges
stratal boundary effectivity remains a powerful tool: Moon and
Swinarski~\cite{MS} established graphical semiampleness for symmetric F-nef
divisors through $n=18$, and Fedorchuk and
Mellit~\cite[Theorem~1.4 and Corollary~1.5]{FM} combined the Strong
F-conjecture for $\M_{0,8}$ with an ascent of effectivity lemma to prove the
symmetric F-conjecture for $n\leq 44$ (and hence the F-conjecture for $\M_g$
for $g\leq 44$ away from characteristic~$2$). Our main result pushes this
bound to $74$.

\begin{thm}\label{T:finite}
Let $4\leq n\leq 74$. Every $S_n$-invariant F-nef divisor on $\M_{0,n}$ is
stratally effective boundary. In particular, the symmetric F-conjecture holds
for $\M_{0,n}$ in this range.
\end{thm}

Combining Theorem~\ref{T:finite} with the Bridge
Theorem~\cite[Theorem~(0.3)]{GKM} immediately yields the following
consequence in higher genus.

\begin{cor}
For every $2\leq g\leq 74$, the F-conjecture holds for $\M_g$ in any characteristic
other than $2$.
\end{cor}

Recall that a partition $p=(p_1,\ldots,p_k)$ of $n$ defines an attaching map
$\att_p\colon \M_{0,k}\to\M_{0,n}$ obtained by gluing fixed rational tails
carrying $p_1,\ldots,p_k$ markings to the $k$ marked points of a moving spine.
A divisor is \emph{stratally effective boundary} if its pullback along every
attaching map is an effective boundary class. The ascent of effectivity lemma
of Fedorchuk and Mellit~\cite[Lemma~5.3]{FM} allows one to merge equal parts
in $p$, thereby reducing Theorem~\ref{T:finite} to partitions of length at
most $8$ (already covered by~\cite[Theorem~1.3]{FM}) and \emph{strict}
partitions of length $k\geq 9$. The smallest strict partition of length $9$ is
$(1,2,\ldots,9)$ of total $45$, which accounts for the earlier bound
$n\leq 44$. For $45\leq n\leq 74$, the remaining strict partitions have
lengths $9$, $10$, and $11$, giving $17{,}022$ cases in total.

Even when $D$ is $S_n$-invariant, the pullback $\att_p^*D$ on $\M_{0,k}$
need not be $S_k$-invariant when the parts $p_i$ are distinct. To certify that
$\att_p^*D$ is an effective boundary class, we construct edge weights on the
complete graph $K_k$ that depend linearly on $D$, such that every boundary
coefficient in the resulting representative is an explicit non-negative
rational combination of the ambient symmetric F-inequalities. In one infinite
family of $9$-part partitions, a single probability distribution on cyclic
orders works uniformly for all choices of the remaining parts.

\begin{thm}\label{T:family}
Let $d,w,x,y,z$ be positive integers, set $N=15d+w+x+y+z$, and let
$p=(d,2d,3d,4d,5d,w,x,y,z)$ in any order. If $D$ is an $S_N$-invariant
F-nef divisor on $\M_{0,N}$, then $\att_p^*D$ is an effective boundary
class on $\M_{0,9}$.
\end{thm}

In Section~\ref{S:att} we review the combinatorial description of
$\att_p^*D$, the Effective Boundary Lemma, and the reduction to strict
partitions. Sections~\ref{S:finite} and~\ref{S:family} present the proofs of
Theorems~\ref{T:finite} and~\ref{T:family}. Finally, in Section~\ref{S:pair}
we examine the problem of lifting graph weightings across an \emph{unequal}
pair merge, showing both why the cut slack of the merged graph cannot be
discarded and where formal obstructions arise for fixed cyclic-order
distributions. Verification details and the complete partition census are
collected in Appendix~\ref{A:data}.

\subsection*{AI disclosure}
The results of this paper---including the certified graph weightings for
$n\leq 74$, the uniform family certificate of Theorem~\ref{T:family}, and the
unequal-pair analysis and formal obstructions of Section~\ref{S:pair}---were
discovered independently by ChatGPT's Dot, which also wrote and ran the
discovery and verification software and drafted the manuscript under the
supervision of Maksym Fedorchuk. Every computational claim is independently
verified by exact integer arithmetic against the archived witnesses.

\subsection*{Acknowledgements}
We warmly thank Keerthi Madapusi for providing the ChatGPT workspace used for
the computations and preparation of this paper.

\section{Attaching maps and effective boundary classes}\label{S:att}

\subsection{Divisor classes}
We work with rational divisor classes in $\Pic(\M_{0,n})\otimes\QQ$
throughout. Write $[n]=\{1,\ldots,n\}$. A $2$-part partition
$I\sqcup I^c=[n]$ is \emph{proper} if $|I|,|I^c|\geq 2$; proper unordered
splits index the boundary divisors $\Delta_{I,I^c}$ of $\M_{0,n}$. By an
\emph{effective boundary} we mean a class represented by a non-negative
$\QQ$-linear combination of boundary divisors.

Let $f\colon \{0,\ldots,n\}\to\QQ$ be a function satisfying $f(0)=0$ and the
complement symmetry $f(t)=f(n-t)$. Adopting the standard convention
$\Delta_{\{i\},\{i\}^c}=-\psi_i$ for singleton splits, we associate to $f$ the
$S_n$-invariant divisor class
\begin{equation}\label{E:divisor}
  D(f)=-\sum_{I\sqcup I^c=[n]} f(|I|)\Delta_{I,I^c},
\end{equation}
where the sum runs over all unordered $2$-part partitions of $[n]$, including
the $n$ singleton splits. Because $\sum_{i=1}^n\psi_i$ lies in the span of the
proper boundary divisors by Keel's relations~\cite{Kee}, every $S_n$-invariant
divisor class admits a unique presentation~\eqref{E:divisor} with $f(1)=0$. We
adopt this normalization in the finite computation of Section~\ref{S:finite},
while allowing $f(1)\neq 0$ in Sections~\ref{S:family} and~\ref{S:pair} where
it is more convenient.

For positive integers $a,b,c,d$ summing to $n$, set
\begin{equation}\label{E:F}
  R_f(a,b,c,d)=f(a)+f(b)+f(c)+f(d)-f(a+b)-f(a+c)-f(b+c).
\end{equation}
This quantity is precisely the degree of $D(f)$ on any F-curve whose four
attaching blocks have sizes $a,b,c,d$. Consequently, $D(f)$ is F-nef if and
only if $R_f(a,b,c,d)\geq 0$ for all positive quadruples $(a,b,c,d)$ summing
to $n$.

\subsection{Restriction to the spine}
Let $p=(p_1,\ldots,p_k)$ be a partition of $n$ with $k\geq 4$, and partition
$[n]$ into blocks of sizes $p_1,\ldots,p_k$. At the $i$th marked point of a
moving $k$-pointed spine, attach a fixed $(p_i+1)$-pointed rational tail
carrying the $i$th block (or simply retain the marking if $p_i=1$). For
$B\subseteq [k]$, set $p_B=\sum_{i\in B}p_i$. Since the normal bundle to the
attaching node restricts to $-\psi_i$ on the spine and proper splits of $[k]$
give the transverse boundary intersections, the pullback of $D(f)$ along
$\att_p\colon\M_{0,k}\to\M_{0,n}$ is given by
\begin{equation}\label{E:restriction}
  \att_p^*D(f)=\sum_{i=1}^k f(p_i)\psi_i
    -\sum_{B\sqcup B^c=[k]}^{\mathrm{proper}} f(p_B)\Delta_{B,B^c}.
\end{equation}
The degree of~\eqref{E:restriction} on an F-curve of $\M_{0,k}$ is again given
by~\eqref{E:F}, evaluated on the four sums of part sizes determined by the
corresponding $4$-part partition of $[k]$. In particular, $\att_p^*D(f)$ is
F-nef whenever $D(f)$ is F-nef.

Given a rational edge weighting $w=(w_{ij})$ of the complete graph $K_k$ on
$[k]$ (where edge weights may have either sign), we denote the weight of the
cut determined by $B\subseteq [k]$ by
\[
  w(\cut B)=\sum_{i\in B,\,j\notin B} w_{ij}.
\]
By the Effective Boundary Lemma~\cite[Lemma~5.4]{FM} (originally
\cite[Lemma~2.3.3]{Fed}), the pullback~\eqref{E:restriction} is an effective
boundary class on $\M_{0,k}$ if and only if there exists a rational edge
weighting $w$ of $K_k$ satisfying
\begin{align}
  w(\cut\{i\}) &= f(p_i) && (i\in [k]), \label{E:degrees}\\
  w(\cut B) &\geq f(p_B) && (2\leq |B|\leq k-2). \label{E:cuts}
\end{align}
We call such a weighting \emph{feasible}. In the resulting effective boundary
representative of $\att_p^*D(f)$, the coefficient of $\Delta_{B,B^c}$ is
precisely the \emph{cut slack} $w(\cut B)-f(p_B)$.

\subsection{Reduction to strict partitions}
Suppose a partition $p$ of length $k$ has two equal parts, and let $p'$ be the
partition of length $k-1$ obtained by merging them. When $D$ is $S_n$-invariant
and F-nef, the ascent of effectivity lemma~\cite[Lemma~5.3]{FM} guarantees
that if $\att_{p'}^*D$ is an effective boundary on $\M_{0,k-1}$, then
$\att_p^*D$ is an effective boundary on $\M_{0,k}$. Repeatedly merging equal
parts therefore reduces the verification of stratal boundary effectivity to
partitions of length $k\leq 8$ together with \emph{strict} partitions of length
$k\geq 9$~\cite[Proposition~5.1]{FM}. Since $\att_p^*D$ remains F-nef, every
partition of length $k\leq 8$ is already handled by the Strong F-conjecture
for $\M_{0,k}$~\cite{FG,Lar,FM}.

For completeness, we recall why stratal boundary effectivity implies nefness
(cf.\ \cite[Effective Dichotomy]{Mor}). Let $C\subset\M_{0,n}$ be an
irreducible complete curve, and choose the minimal closed boundary stratum
containing $C$ (allowing $\M_{0,n}$ itself). That stratum is the image of a
finite gluing morphism from a product $\prod_v \M_{0,k_v}$ indexed by the
vertices of the dual tree, and by~\eqref{E:restriction} the pullback of $D$
to this product is the sum of the pullbacks of its spine restrictions
$\att_{p^{(v)}}^*D$ from each factor. Choosing an effective boundary
representative on each factor $\M_{0,k_v}$, let $C'$ be an irreducible
component of the preimage of $C$ dominating $C$. By minimality of the stratum,
$C'$ meets the interior of $\prod_v\M_{0,k_v}$ and hence is not contained in
the support of any boundary divisor pulled back from a factor. Thus the sum
of these effective boundary representatives pairs non-negatively with $C'$,
and dividing by the degree of $C'\to C$ yields $D\cdot C\geq 0$.

\section{Proof of Theorem~\ref{T:finite}}\label{S:finite}

\subsection{Cyclic weights}
A natural family of edge weightings satisfying~\eqref{E:degrees}
automatically comes from cyclic orderings of the parts
(cf.~\cite[Lemma~5.3.4]{Fed}). Fix a cyclic order on $[k]$. For two
distinct labels $i,j\in [k]$, let $g$ be the sum of the parts $p_\ell$
strictly between $i$ and $j$ along one of the two arcs joining them, and
define the \emph{cyclic weight} of the edge $ij$ by
\begin{equation}\label{E:cyclic}
  2w_{ij} = f(g+p_i) + f(g+p_j) - f(g) - f(g+p_i+p_j).
\end{equation}
Complement symmetry $f(t)=f(n-t)$ ensures that $w_{ij}$ does not depend on
which of the two arcs is chosen. Holding $i$ fixed and summing~\eqref{E:cyclic}
over $j\neq i$ in cyclic order telescopes to $f(p_i)+f(n-p_i)-2f(0)=2f(p_i)$,
so every cyclic weighting satisfies~\eqref{E:degrees}. Consequently, any
rational probability distribution on cyclic orders produces an averaged
weighting satisfying~\eqref{E:degrees}.

Cut slacks for a single cyclic order have an equally clean structure. If a cut
$B\sqcup B^c$ partitions the cycle into two contiguous arcs, the same
telescoping sum shows that $w(\cut B)=f(p_B)$, so its cut slack vanishes.
Suppose next that $B$ and $B^c$ alternate around four contiguous arcs of
masses $a,b,c,d$, with $B$ given by the union of the $a$-arc and the $c$-arc.
Double telescoping of~\eqref{E:cyclic} shows that twice the total edge weight
between the $a$-arc and the $c$-arc equals
$f(a+b)+f(b+c)-f(b)-f(a+b+c)$. Since the two arcs have cut
weights $f(a)$ and $f(c)$, respectively, subtracting this double cross-term from $f(a)+f(c)$
gives
\[
  w(\cut B) = f(a)+f(b)+f(c)+f(d)-f(a+b)-f(b+c),
\]
where we used $f(a+b+c)=f(d)$. Subtracting $f(p_B)=f(a+c)$ shows that the cut
slack is precisely $R_f(a,b,c,d)$, which is automatically non-negative when
$D(f)$ is F-nef. In particular, any cyclic order with at most four transitions
on a given cut $B$ automatically has non-negative slack on $B$---an observation
we will return to in Section~\ref{S:pair}.

\begin{example}\label{ex:four}
Take the cyclic order $(1,2,3,4)$ on four unit parts and set $v=f(2)$ in the
normalization $f(1)=0$. By~\eqref{E:cyclic}, the four adjacent edges have
weight $-v/2$ and the two diagonals have weight $v$, so every vertex has
degree $0=f(1)$. The two contiguous splits have cut weight $v$ and slack $0$,
whereas the alternating split has cut weight $-2v$ and slack
$-2v-v=-3v=R_f(1,1,1,1)$.
\end{example}

\subsection{Certificates for the cut inequalities}
For each strict partition $p$ in our computation, we construct edge weights
$w_{ij}$ that are rational linear forms in the independent coordinates
$f(2),\ldots,f(\lfloor n/2\rfloor)$ (with $f(1)=0$). Writing $L$ for a common
positive integer denominator of the edge weights for $p$, each proper cut $B$
is certified by a positive integer scaling factor $h$ and non-negative
integers $c_\nu$ satisfying the exact identity of linear forms
\begin{equation}\label{E:certificate}
  hL\bigl(w(\cut B)-f(p_B)\bigr) = \sum_\nu c_\nu R_f(\nu),
\end{equation}
where $\nu$ ranges over all positive $4$-part partitions of $n$. Because
\eqref{E:certificate} holds identically as linear forms in $f$, a single
certificate for $p$ proves all cut inequalities~\eqref{E:cuts} simultaneously
over the entire $S_n$-invariant F-nef cone. In practice, linear programming is
used to locate sparse supports for the edge forms and multipliers $c_\nu$; the
verifier then discards all floating-point output, reconstructs the exact
rational edge forms, and checks~\eqref{E:degrees} and~\eqref{E:certificate}
coefficient-by-coefficient in exact integer arithmetic.

\begin{proof}[Proof of Theorem~\ref{T:finite}]
By Section~\ref{S:att}, it suffices to check every strict partition of $n$ of
length $k\geq 9$. The minimum possible sum of $k$ distinct positive integers
is $k(k+1)/2$, so no such partition exists for $n\leq 44$, and every strict
partition with $n\leq 74$ has length $k\leq 11$. Table~\ref{tab:length}
summarizes the counts by length across $45\leq n\leq 74$. For every one of
these $17{,}022$ partitions, our certified linear edge weights satisfy the
degree identities~\eqref{E:degrees} and the exact integer cut
identities~\eqref{E:certificate}, producing an effective boundary
representative of $\att_p^*D$ on $\M_{0,k}$ for every $S_n$-invariant F-nef
divisor $D$. The complete breakdown by $n$ and the verification protocol are
detailed in Appendix~\ref{A:data}. Hence $D$ is stratally effective boundary
and therefore nef.
\end{proof}

\begin{table}[htbp]
\caption{Strict partitions of $n\leq 74$ of length at least $9$.}
\label{tab:length}
\centering\small
\begin{tabular}{rrrr}
\toprule
Length & Partitions & Proper cuts & Degree identities\\
\midrule
9  & 15,055 & 3,703,530 & 135,495\\
10 & 1,900  & 951,900   & 19,000\\
11 & 67     & 67,804    & 737\\
\midrule
Total & 17,022 & 4,723,234 & 155,232\\
\bottomrule
\end{tabular}
\end{table}

\section{Proof of Theorem~\ref{T:family}}\label{S:family}

To handle all partitions $(d,2d,3d,4d,5d,w,x,y,z)$ simultaneously with a
single finite computation, we lift the cut-slack identities to a formal
universal model. Consider the template partition
\[
  p^0=(1,2,3,4,5,16,32,64,128), \qquad \sum_{i=1}^9 p_i^0 = 255.
\]
For any split of $[9]$, take the side avoiding the final label $9$ (of mass
$128$). Its mass $t$ lies in $\{0,\ldots,127\}$ and has a unique base-$16$
decomposition $t=u+16m$ with $0\leq u\leq 15$ and $0\leq m\leq 7$. Here the
low digit $u$ records the sum of the chosen parts among $\{1,2,3,4,5\}$, while
writing $m=m_0+2m_1+4m_2$ in binary records exactly which of the blocks
$16,32,64$ are included.

Introduce independent formal variables $X_1,\ldots,X_{127}$ and set $X_0=0$.
In the cyclic-weight formula~\eqref{E:cyclic} for $p^0$, every argument of $f$
is the mass of a union of whole blocks; replacing any union containing the
final block by its complement gives an index in $\{0,\ldots,127\}$ and hence a
formal variable $X_t$. We consider all triples of positive indices
$a,b,c\in\{1,\ldots,127\}$ whose low digits satisfy $u_a+u_b+u_c\leq 15$ and
whose $3$-bit masks $m_a,m_b,m_c$ are pairwise disjoint. Because these
conditions prevent any carry, $a+b+c\leq 127$, and we define the corresponding
\emph{formal F-row} by
\begin{equation}\label{E:formal}
  X_a+X_b+X_c+X_{a+b+c}-X_{a+b}-X_{a+c}-X_{b+c}.
\end{equation}
Our archived certificate provides an explicit rational probability
distribution on cyclic orders of $[9]$ together with exact non-negative
rational combinations of the formal F-rows~\eqref{E:formal} that equal each
of the $246$ proper cut slacks (and verifies all $9$ degree identities).

As in Section~\ref{S:finite}, the certificate is computed and verified on the
hyperplane $X_1=0$. To lift these linear identities to unrestricted $X_1$,
consider the quadratic evaluation $q(t)=t(255-t)$ on $\{1,\ldots,127\}$.
Direct expansion shows that $q$ annihilates every formal F-row~\eqref{E:formal}
and that its cyclic edge weights~\eqref{E:cyclic} are $w_{ij}=p_i^0p_j^0$,
independent of the cyclic order. Consequently, for any probability
distribution on cyclic orders, every cut of mass $t$ (including the singleton
cuts) has cut weight $t(255-t)=q(t)$. Thus the difference between the two sides of each cut-slack and
degree identity vanishes on $q$. Since $q(1)=254\neq 0$, we have
$\QQ^{127}=\{X_1=0\}\oplus\QQ\cdot q$, so the identities verified on $X_1=0$
hold identically for independent variables $X_1,\ldots,X_{127}$.

\begin{proof}[Proof of Theorem~\ref{T:family}]
Let $D=D(f)$ be an $S_N$-invariant F-nef divisor on $\M_{0,N}$, where
$N=15d+w+x+y+z$. Specialize the formal variables by setting
\begin{equation}\label{E:transfer}
  X_{u+16m} = f(du + wm_0 + xm_1 + ym_2)
  \qquad (0\leq u\leq 15,\; 0\leq m\leq 7),
\end{equation}
where $m=m_0+2m_1+4m_2$ is the binary expansion of $m$. Because the low digits
of any formal triple $(a,b,c)$ sum to at most $15$ and their bit masks are
pairwise disjoint, the map $u+16m\mapsto du+wm_0+xm_1+ym_2$ is additive on
$a,b,c$. Writing $A,B,C$ for the images of $a,b,c$, we have $A,B,C>0$ and
$A+B+C\leq 15d+w+x+y=N-z$, so $N-A-B-C\geq z>0$. By complement symmetry of
$f$, the formal F-row~\eqref{E:formal} specializes to
$R_f(A,B,C,N-A-B-C)\geq 0$.

Similarly, for every union of blocks along a cyclic order of $[9]$, either the
union avoids the $z$-block and its mass matches~\eqref{E:transfer} directly,
or it contains the $z$-block and its complement avoids it, in which case
complement symmetry $f(t)=f(N-t)$ again identifies the specialized variable
with the arc term required by~\eqref{E:cyclic}, regardless of the relative
sizes of $w,x,y,z$. The specialized cyclic-order distribution therefore
satisfies~\eqref{E:degrees} and~\eqref{E:cuts} for $p$, and the Effective
Boundary Lemma shows that $\att_p^*D$ is an effective boundary class on
$\M_{0,9}$.
\end{proof}

The same transfer mechanism also produces uniform certificates for $12$-part
families; in particular, the archived family certificates already cover every
strict partition of length $12$ at totals $n=78,79,80,81,82$ (where the
counts are $1,1,2,3,5$, respectively), although proving stratal boundary
effectivity at those totals would also require certifying the shorter strict
partitions of lengths $9,10,11$.

\section{Splitting an unequal pair}\label{S:pair}

The ascent of effectivity lemma~\cite[Lemma~5.3]{FM} lifts an effective
boundary weighting whenever two \emph{equal} parts are split apart. A natural
route toward higher $n$ or broader infinite families is to ask when a feasible
weighting on a merged partition lifts after splitting an \emph{unequal} pair
of parts $a\neq b$.

Let $R$ denote the remaining labels of the partition, and let $u_i$ be the
weight of the edge from the merged vertex (of mass $a+b$) to $i\in R$ in a
merged weighting. Keeping all edges inside $R$ unchanged, we seek shifts
$(z_i)_{i\in R}$ defining lifted weights on the unmerged graph via
\begin{equation}\label{E:lift}
  w_{ai}=\tfrac12(u_i+z_i),\qquad
  w_{bi}=\tfrac12(u_i-z_i),\qquad
  w_{ab}=\tfrac12\bigl(f(a)+f(b)-f(a+b)\bigr).
\end{equation}
For each subset $S\subseteq R$, let $A=\sum_{i\in S}p_i$ be its total mass,
set $z(S)=\sum_{i\in S}z_i$, and let $W(S)$ be the cut weight between $S$ and
$R\setminus S$ in the induced graph on $R$. We say that a cut $B\sqcup B^c$ is
\emph{tight} if its cut slack vanishes, i.e., $w(\cut B)=f(p_B)$.

\begin{lem}\label{L:pair}
A feasible weighting of the merged graph lifts to a feasible weighting on the
unmerged partition via~\eqref{E:lift} if and only if the shifts satisfy
\begin{equation}\label{E:shifts}
  z(R)=f(a)-f(b),\qquad
  z(S)\leq f(a)+W(S)-f(a+A) \qquad (S\subseteq R).
\end{equation}
Moreover, as the feasible merged weighting varies, the lifts~\eqref{E:lift}
produce precisely those feasible weightings on the unmerged partition for
which the pair cut $\{a,b\}$ is tight.
\end{lem}

\begin{proof}
Since $\sum_{i\in R}u_i=f(a+b)$, the degrees of $a$ and $b$ under~\eqref{E:lift}
are $\frac12(f(a)+f(b)+z(R))$ and $\frac12(f(a)+f(b)-z(R))$, respectively,
which equal $f(a)$ and $f(b)$ if and only if $z(R)=f(a)-f(b)$. Any cut keeping
$a$ and $b$ on the same side has the same cut weight as in the merged graph,
so its inequality holds automatically (and in particular the cut $\{a,b\}$ is
tight). For a cut separating $a$ and $b$, we may take the side containing $a$
to be $\{a\}\cup S$ with $S\subseteq R$; a direct calculation gives its cut
weight as
\[
  w(\cut(\{a\}\cup S)) = w_{ab} + \tfrac12\sum_{i\in R} u_i + W(S) - z(S)
  = f(a)+W(S)-z(S),
\]
so the cut inequality $w(\cut(\{a\}\cup S))\geq f(a+A)$ is equivalent to the
inequality in~\eqref{E:shifts}. Conversely, if a feasible weighting on the
unmerged partition is tight on $\{a,b\}$, then merging $a$ and $b$ yields a
feasible merged weighting with degree $f(a+b)$ at the merged vertex; the
degree equations at $a$ and $b$ force $w_{ab}$ to agree with~\eqref{E:lift},
and setting $z_i=w_{ai}-w_{bi}$ recovers the lift.
\end{proof}

When $a=b$, the shift $z_i=0$ satisfies~\eqref{E:shifts} automatically: adding
the merged cut inequalities for $S$ and $R\setminus S$ gives the lower bound
\begin{equation}\label{E:West}
  W(S) \geq \tfrac12\bigl(f(A)+f(a+b+A)-f(a+b)\bigr),
\end{equation}
and substituting~\eqref{E:West} into~\eqref{E:shifts} reduces the bound to
$R_f(a,a,A,n-2a-A)\geq 0$, recovering \cite[Lemma~5.3]{FM}. The following
example shows that for unequal parts $a\neq b$, this naive lower estimate on
$W(S)$ is too weak: one cannot forget the positive cut slacks already present
in the merged graph.

\begin{example}\label{ex:71}
At $n=71$, take $p=(1,2,3,4,5,6,7,8,9,10,16)$ and split the unequal pair
$(a,b)=(1,2)$. Consider the standard F-nef function $f(t)=r(71-r)$, where
$0\leq r<71$ and $r\equiv 2t\pmod{71}$ (here $f(1)=138\neq 0$, so we use the
unnormalized presentation~\eqref{E:divisor}). The table below compares, for
three subsets $S\subseteq R$ forming a partition of $R$, the \emph{estimated
bound} obtained by substituting~\eqref{E:West} into~\eqref{E:shifts} against
the \emph{exact bound} using the actual values of $W(S)$ from a recorded
merged graph:
\[
\begin{array}{@{}lrrrr@{}}
\toprule
 S & W(S) & \text{Estimated bound} & \text{Exact bound} & z(S)\\
\midrule
 \{3,4\}     & 714    & -28  & -28    & -28\\
 \{5,7,8,9\} & 1{,}826 & -116 & 1{,}304 & -116\\
 \{6,10,16\} & 916    & -128 & 724    & 14\\
\bottomrule
\end{array}
\]
Because the three sets partition $R$, any valid shift must have
$z(S)$ summing to $f(1)-f(2)=-130$. The estimated bounds sum only to $-272$,
making~\eqref{E:shifts} infeasible if $W(S)$ is replaced by~\eqref{E:West},
whereas the actual cut slacks of the merged graph leave ample room for a lift
(as witnessed by the last column).
\end{example}

In cyclic-weight language, forcing the pair cut $\{a,b\}$ to be tight is
achieved by restricting to cyclic orders in which $a$ and $b$ are adjacent.
Averaging over all cyclic orders with the parts $1$ and $2$ adjacent yields
certificates valid on the entire ambient F-nef cone for all seven $11$-part
strict partitions of $71$. Moreover, the core $(1,2,\ldots,10)$ admits a
uniform certificate tight on the cut separating the first two labels from the others for every partition of the form
$(d,2d,\ldots,10d,z)$ with arbitrary positive integers $d,z$.

On the other hand, uniform averaging over all adjacent orders does not always
succeed without refinement. For $p=(1,2,3,4,5,10,11,12,23)$, the uniform
average over all cyclic orders with $1$ and $2$ adjacent yields a negative
scaled slack of $-4{,}200$ on the cut isolating the first five parts
$\{1,2,3,4,5\}$ (bitmask~$31$) for one recorded ambient F-nef function.
However, in keeping with the remark in Section~\ref{S:finite}, restricting the
average to those adjacent orders having at most four transitions on that cut
restores feasibility for all $246$ proper cuts on the entire ambient F-nef
cone.

\subsection{Obstructions to a fixed distribution}
One might hope that every partition family admits a single fixed probability
distribution on cyclic orders working on its formal cone. Two explicit
obstructions show the limits of this approach:
\begin{enumerate}
\item For the $9$-part family $(d,2d,3d,4d,5d,6d,x,y,z)$, there exists a
single weighted distribution on cyclic orders certifying boundary effectivity of these pullbacks.
If, however, one additionally requires the first two parts $(d,2d)$ to be
adjacent, an obstruction appears on the formal cone: we found $28$ positively
weighted test pairs (each consisting of a cut and a formal F-nef function)
whose $S_3$-symmetrized weighted sum of slacks is strictly negative on every
one of the $5{,}040$ adjacent cyclic orders (up to rotation and reversal). By
linearity, no probability distribution supported on adjacent orders can work
on the formal cone.

\item For the $9$-part family with core $(d,2d,3d,4d)$ and five variable
parts, even without an adjacency constraint, a single test pair symmetrized
over the $S_5$-permutations of the five variable parts achieves a strictly
negative score on all $20{,}160$ dihedral cyclic orders (with maximum integer
score $-2{,}808$). At the representative total $351$, however, this formal
test function fails a genuine ambient F-inequality, giving
$R_f(1,1,10,339)=-66<0$. Thus the obstruction is an artifact of working on
the larger formal cone rather than the true ambient symmetric F-nef cone.
\end{enumerate}
For each of the $295$ distinct three-variable test functions and each of the
$195$ five-variable test functions, we found an exact feasible graph with the
pair cut tight, allowing the graph to depend on the function.

\appendix
\section{Verification and partition census}\label{A:data}

\subsection{Enumeration and indexing}
We represent a strict partition of $n$ of length $k$ as an increasing
$k$-tuple $(p_1<\cdots<p_k)$. Subtracting $(1,2,\ldots,k)$ yields a weakly
increasing $k$-tuple of non-negative integers summing to $n-k(k+1)/2$, so the
number of strict partitions of $n$ of length $k$ is
\[
  [x^{\,n-k(k+1)/2}]\prod_{j=1}^k(1-x^j)^{-1}.
\]
The verifier checks the archived partition keys against an independent
enumeration using this count. Proper cuts of $[k]$ are indexed by the side
avoiding the last label $k$, encoded as a bitmask on $\{0,\ldots,k-2\}$;
excluding the empty set and the $k$ singleton splits leaves $2^{k-1}-1-k$
proper cuts. Ambient F-rows are indexed from zero by non-decreasing positive
quadruples summing to $n$, ordered lexicographically. Table~\ref{tab:census}
records the full census for $45\leq n\leq 74$.

\subsection{Verification of the certificates}
For each partition tuple, the verifier regenerates all integer F-rows from
scratch and checks every singleton degree equality~\eqref{E:degrees} and
proper cut identity~\eqref{E:certificate} by exact integer arithmetic,
confirming the output of numerical linear programming without floating-point
error. The certificates are organized into archives covering $n\leq 66$,
$67\leq n\leq 70$, and $71\leq n\leq 74$ (a complete audit of $n=74$, the
largest single total with $3{,}037$ partitions and $871{,}819$ proper cuts,
ran in $174.2$ seconds).

The archive for $n\leq 66$ is verified using its bundled script
\texttt{replay.py}. To audit the $67\leq n\leq 70$ archive (and similarly for
the $71\leq n\leq 74$ databases by substituting the corresponding range), run
\begin{verbatim}
python -Bu research.py audit 67 70 --workers 3
\end{verbatim}
from the extracted archive directory. A separate transfer archive includes a
standard-library verifier checking the family certificates of
Section~\ref{S:family}, the seven $11$-part partitions of $71$ with tight pair
cut, the refined adjacent-order average at bitmask~$31$, and the formal
obstructions of Section~\ref{S:pair} (running in $19.6$ seconds) via
\begin{verbatim}
python -B verify_project.py
\end{verbatim}

\par\textbf{Data availability.}
The exact certificates, verification software, and replay instructions
are available in the
\href{https://github.com/maksym-fedorchuk-math/symmetric-F-conjecture/releases/tag/v1.0.0}
{version~1.0.0 reproducibility archive}.
The archives also record SHA-256 digests, indexing conventions, verification
timings, and expected partition counts.

\subsection*{AI assistance}
An OpenAI assistant helped develop and run the certificate
discovery and verification software, analyze the transfer examples and
obstructions, and draft the manuscript. All reported verification results
were checked directly against the archived exact witnesses.

\clearpage
\begin{table}[!ht]
\centering\small
\renewcommand{\arraystretch}{0.93}
\caption{Strict partitions of length $k\geq 9$ by total $n$.}
\label{tab:census}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$n$ & $k=9$ & $k=10$ & $k=11$ & Partitions & Proper cuts & Degrees\\
\midrule
45 & 1 & 0 & 0 & 1 & 246 & 9\\
46 & 1 & 0 & 0 & 1 & 246 & 9\\
47 & 2 & 0 & 0 & 2 & 492 & 18\\
48 & 3 & 0 & 0 & 3 & 738 & 27\\
49 & 5 & 0 & 0 & 5 & 1,230 & 45\\
50 & 7 & 0 & 0 & 7 & 1,722 & 63\\
51 & 11 & 0 & 0 & 11 & 2,706 & 99\\
52 & 15 & 0 & 0 & 15 & 3,690 & 135\\
53 & 22 & 0 & 0 & 22 & 5,412 & 198\\
54 & 30 & 0 & 0 & 30 & 7,380 & 270\\
55 & 41 & 1 & 0 & 42 & 10,587 & 379\\
56 & 54 & 1 & 0 & 55 & 13,785 & 496\\
57 & 73 & 2 & 0 & 75 & 18,960 & 677\\
58 & 94 & 3 & 0 & 97 & 24,627 & 876\\
59 & 123 & 5 & 0 & 128 & 32,763 & 1,157\\
60 & 157 & 7 & 0 & 164 & 42,129 & 1,483\\
61 & 201 & 11 & 0 & 212 & 54,957 & 1,919\\
62 & 252 & 15 & 0 & 267 & 69,507 & 2,418\\
63 & 318 & 22 & 0 & 340 & 89,250 & 3,082\\
64 & 393 & 30 & 0 & 423 & 111,708 & 3,837\\
65 & 488 & 42 & 0 & 530 & 141,090 & 4,812\\
66 & 598 & 55 & 1 & 654 & 175,675 & 5,943\\
\midrule
Through 66 & 2,889 & 194 & 1 & 3,084 & 808,900 & 27,952\\
\midrule
67 & 732 & 75 & 1 & 808 & 218,659 & 7,349\\
68 & 887 & 97 & 2 & 986 & 268,823 & 8,975\\
69 & 1,076 & 128 & 3 & 1,207 & 331,860 & 10,997\\
70 & 1,291 & 164 & 5 & 1,460 & 404,810 & 13,314\\
71 & 1,549 & 212 & 7 & 1,768 & 494,350 & 16,138\\
72 & 1,845 & 267 & 11 & 2,123 & 598,769 & 19,396\\
73 & 2,194 & 340 & 15 & 2,549 & 725,244 & 23,311\\
74 & 2,592 & 423 & 22 & 3,037 & 871,819 & 27,800\\
\midrule
Total & 15,055 & 1,900 & 67 & 17,022 & 4,723,234 & 155,232\\
\bottomrule
\end{tabular}
\end{table}

\end{document}